\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,indentfirst}
\usepackage[letterpaper,textwidth=6.19in,textheight=9.03in,centering,headsep=16pt]{geometry}
\usepackage{microtype,xcolor}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=red,urlcolor=blue,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={2-Calabi–Yau Tilted Algebras Do Not Determine Their Triangulated Categories},pdfauthor={}}
\allowdisplaybreaks[1]
\newtheorem{mainthm}{Theorem}

\newtheorem{prop}{Proposition}[section]
\newtheorem{lem}[prop]{Lemma}
\newcommand{\C}{\mathcal C}
\newcommand{\CC}{\mathbb C}
\newcommand{\Qv}{\mathcal Q}

\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\add}{add}
\DeclareMathOperator{\per}{per}
\newcommand{\Dfd}{\mathcal D_{\mathrm{fd}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\title[2-Calabi--Yau tilted algebras]{2-Calabi--Yau Tilted Algebras Do Not Determine\\ Their Triangulated Categories}
\date{January 4, 2027}
\begin{document}
\begin{abstract}
We give a negative answer to a question recorded by Amiot, Reiten and Todorov in 2009. We construct uncountably many Hom-finite algebraic $2$-Calabi--Yau categories which are pairwise $\CC$-linearly triangle inequivalent and share a $99$-dimensional $2$-Calabi--Yau tilted algebra.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}

Let $k$ be an algebraically closed field. For a finite acyclic quiver $Q$, Buan, Marsh, Reineke, Reiten and Todorov \cite{BMRRT} introduced the cluster category of $Q$ in their study of cluster combinatorics. It is the orbit category of the bounded derived category of finite-dimensional right $kQ$-modules by $\tau^{-1}\Sigma$, where $\tau$ is the Auslander--Reiten translation and $\Sigma$ is the suspension. Keller \cite{K} proved that this orbit category has a natural triangulated structure. The image of the regular module is a cluster-tilting object with endomorphism algebra $kQ$.

Write $\C(X,Y)$ for the morphism space in a $k$-linear triangulated category $\C$. We call $\C$ Hom-finite if these spaces are finite-dimensional, and algebraic if it is $k$-linearly triangle equivalent to the stable category of a $k$-linear Frobenius exact category. Put $D=\Hom_k(-,k)$. A Hom-finite category $\C$ is $2$-Calabi--Yau if there are bifunctorial isomorphisms
\[
 D\C(X,Y)\simeq\C(Y,\Sigma^2 X).
\]
In such a category an object $T$ is cluster-tilting if $\C(T,\Sigma X)=0$ holds precisely for $X\in\add T$, where $\add T$ consists of the direct summands of finite direct sums of copies of $T$. In a $2$-Calabi--Yau category, duality identifies $D\C(T,\Sigma X)$ with $\C(X,\Sigma T)$. The algebra $\End_{\C}(T)$ is called a $2$-Calabi--Yau tilted algebra.

How much of $\C$ can one recover from this algebra? For a cluster-tilting object $T$ in a Hom-finite $2$-Calabi--Yau category with split idempotents, the functor $\C(T,-)$ induces an equivalence from the quotient of $\C$ by the ideal of maps factoring through $\add\Sigma T$ to the category of finite-dimensional right $\End_{\C}(T)$-modules \cite[Theorem~4.1]{Re}. When $\C$ is the stable category of a $k$-linear Frobenius category with split idempotents, Keller and Reiten \cite[\S2.1]{KR} proved that if the quiver of the endomorphism algebra of a basic cluster-tilting object is acyclic, then $\C$ is triangle equivalent to the cluster category of that quiver. Here basic means that the indecomposable summands are pairwise nonisomorphic.

Amiot \cite{A} constructed generalized cluster categories from finite-dimensional $k$-algebras of global dimension at most two and from quivers with potential. In comparing such categories with stable categories arising from preprojective algebras, Amiot, Reiten and Todorov constructed a triangle functor carrying one cluster-tilting object to the other and compared their endomorphism algebras. In the introduction to their 2009 preprint \cite[p.~2]{ART} they noted that it was unknown in general whether the algebra isomorphism alone suffices. Reiten discussed the question in 2010 \cite[\S4.1, p.~539]{Re}. In the setting of Fu and Geng \cite[p.~2]{FG} in 2020 the question takes the following form.

\smallskip
\noindent\textbf{Question.} \emph{Let $\C$ and $\C'$ be Hom-finite algebraic $2$-Calabi--Yau triangulated categories over $k$ with cluster-tilting objects $T$ and $T'$, respectively. If $\End_{\C}(T)\simeq\End_{\C'}(T')$ as $k$-algebras, are $\C$ and $\C'$ triangle equivalent?}
\smallskip

Fu and Geng \cite[Theorem~1.1]{FG} proved a recognition theorem for the cluster category of a weighted projective line with at most three weights or of tubular type. If this category shares a $2$-Calabi--Yau tilted algebra with the generalized cluster category of a Jacobi-finite quiver with non-degenerate potential, the two are triangle equivalent. Jacobi-finiteness means that the complete Jacobian algebra is finite-dimensional.

For Hom-finite Krull--Schmidt algebraic $2$-Calabi--Yau categories with basic cluster-tilting objects, Yang \cite[Theorem~3.16(a) and Corollary~3.19]{Y} gave a description in terms of two-term complexes. For a fixed $T$, quotienting by the ideal generated by maps $\Sigma T_1\to T_2$ with $T_1,T_2\in\add T$ gives an additive equivalence with the homotopy category of two-term complexes of finitely generated projectives over $\End_{\C}(T)$ in degrees $-1,0$. He proved recognition when the algebra is self-injective and one of the categories is connected, standard and has only finitely many indecomposables up to isomorphism.

For a Jacobi-finite quiver with potential, the canonical cluster-tilting object in the generalized cluster category has the Jacobian algebra as its endomorphism algebra \cite[Lemma~2.8]{KY}, \cite[Theorem~5.8(c) and Remark~5.16]{IY}. Over $\CC$, Hua and Zhou \cite[Theorems~3.5 and~4.3]{HZ} showed that for a fixed finite quiver and Jacobi-finite potentials of order at least three, an isomorphism of Jacobian algebras fixing the vertex idempotents and matching the classes of the potentials modulo commutators gives right equivalence and an isomorphism of the complete Ginzburg differential graded (dg) algebras. A right equivalence is a continuous automorphism of the complete path algebra fixing the vertices and carrying one potential to the other up to cyclic equivalence. The question above supplies only the ordinary algebra.

For every $m>2$ and every Dynkin quiver $Q$, Ladkani \cite[Proposition~3.31]{Lad} constructed an $m$-Calabi--Yau category inequivalent to the $m$-cluster category of $Q$. His $m$-cluster-tilting object $T$ has endomorphism algebra $kQ$, but the dimension of the morphism space from $T$ to $\Sigma^{2-m}T$ exceeds the corresponding dimension for every $m$-cluster-tilting object with that algebra in the $m$-cluster category. For $m=2$ this space is the endomorphism algebra itself.

We give a negative answer in dimension two. An additive triangle equivalence here means an exact equivalence of the underlying triangulated categories, with arbitrary action on scalars.

\begin{mainthm}\label{thm:negative}
There is a connected $99$-dimensional complex algebra which is the endomorphism algebra of a basic cluster-tilting object in a family of Hom-finite algebraic $2$-Calabi--Yau triangulated categories with split idempotents indexed by the positive real numbers. Distinct indices give categories which are inequivalent under $\CC$-linear triangle equivalences. Two of them admit no additive triangle equivalence.
\end{mainthm}

Hereafter $k=\CC$. Let $\Qv$ have vertices $L,R$, two loops $x_i,y_i$ at each vertex $i$, and one arrow $c:L\to R$. Set
\begin{equation}\label{eq:potential}
 U(x,y)=x^2y-\tfrac14 y^4+\tfrac15 y^5,\qquad
 W_\lambda=U(x_L,y_L)+\lambda U(x_R,y_R)\qquad(\lambda\in k^\times).
\end{equation}
Let $\C_\lambda$ be the generalized cluster category of $(\Qv,W_\lambda)$, with canonical cluster-tilting object $T_\lambda$ as in Section~\ref{sec:cat}. Write $\Aut(k)$ for the group of field automorphisms of $k$.

\begin{mainthm}\label{thm:class}
The algebras $\End_{\C_\lambda}(T_\lambda)$ are all isomorphic to the algebra $\Lambda$ in \eqref{eq:triangular}. For $\lambda,\mu\in k^\times$ the following hold.
\begin{enumerate}
\item There is a $k$-linear triangle equivalence $\C_\lambda\to\C_\mu$ if and only if $\lambda=\mu$ or $\lambda=-1/\mu$.
\item There is an additive triangle equivalence $\C_\lambda\to\C_\mu$ if and only if some $\sigma\in\Aut(k)$ satisfies $\sigma(\lambda)=\mu$ or $\sigma(\lambda)=-1/\mu$.
\end{enumerate}
\end{mainthm}

In particular, $W_1$ and $W_2$ give the two examples in the last assertion of Theorem~\ref{thm:negative}. To see how the parameter enters, consider the triple Toda bracket at each summand of $T_\lambda$ formed from the two local relations. Let $s=c^*$ be the reverse arrow of degree $-1$ in the Ginzburg dg algebra. The brackets at $L$ and $R$ contain $-cs$ and $\lambda^{-1}sc$, respectively. All members of each bracket have the same length-two part modulo boundaries. To remove the choice of $T_\lambda$, we determine the possible images of this object up to suspension. Shifting just one summand accounts for the second parameter $-1/\lambda$.

\section{The common Jacobian algebra}\label{sec:algebra}

We write paths in the order of traversal. The complete path algebra is the product of the spaces spanned by paths of each length. A potential is a series of cycles of length at least two, modulo cyclic rotation in each length. For an arrow $a$, the cyclic derivative $\partial_a$ cuts a cyclic word at each occurrence of $a$, deletes that occurrence and adds the remaining words starting just after the cut. The complete Jacobian algebra is the quotient by the closed ideal generated by all cyclic derivatives.

Put $\lambda_L=1$ and $\lambda_R=\lambda$. Suppressing the vertex index on the loops, we have
\[
 \partial_x W_\lambda=\lambda_i(xy+yx),\quad
 \partial_y W_\lambda=\lambda_i(x^2-y^3+y^4),\quad
 \partial_c W_\lambda=0.
\]
Indeed the two cuts at $x$ in $x^2y$ give $xy$ and $yx$, and the $j$ cuts in $y^j$ give $jy^{j-1}$. Thus the Jacobian algebra is independent of $\lambda$. Since no cycle traverses $c$, at either vertex the corner is
\[
 B=k\langle\!\langle x,y\rangle\!\rangle/\overline{(xy+yx,\ x^2-y^3+y^4)},
\]
where the bar denotes closure for the path length topology.

Brown and Wemyss \cite[Proposition~4.2 and Remark~4.8]{BW} give this local example up to change of variables and a nonzero scalar. In their potential $X^5+X^4-XY^2$ put $X=ty$, $Y=rx$, where $t=-4/5$ and $r^2=4t^3$. Cyclic rotation of $yx^2$ gives $-4t^4 U(x,y)$ for the resulting potential.

\begin{lem}\label{lem:basis}
The algebra $B$ is local with radical $J=(x,y)$. A basis is
\begin{equation}\label{eq:basis}
 1,\ y,\ y^2,\ y^3,\ y^4,\ y^5,\ x,\ xy,\ xy^2.
\end{equation}
\end{lem}
\begin{proof}
Since $y^j x=(-1)^jxy^j$, comparison of $x(x^2)$ and $(x^2)x$ gives
\[
 xy^3-xy^4=-xy^3-xy^4.
\]
Hence $xy^3=0$, $x^3=0$ and $0=x^2y^3=y^6(1-y)$. The geometric series in $y$ inverts $1-y$, so $y^6=0$. Moving every $x$ to the left and replacing $x^2$ by $y^3-y^4$ never decreases length. Thus all words of length at least six vanish. By closure their series vanish as well, and \eqref{eq:basis} spans.

For independence take a vector space with basis $u_0,\ldots,u_5,v_0,v_1,v_2$, and define the following operators on these basis vectors, interpreting out-of-range indices on the right as zero.
\[
 \begin{array}{ll}
 y u_j=u_{j+1},&y v_j=-v_{j+1},\\
 x u_j=v_j,&x v_j=u_{j+3}-u_{j+4}.
 \end{array}
\]
On $u_j$ the summands of $xy+yx$ give $v_{j+1}$ and $-v_{j+1}$, and on $v_j$ they give $-u_{j+4}+u_{j+5}$ and its negative. Both $x^2$ and $y^3-y^4$ send $u_j$ to $u_{j+3}-u_{j+4}$ and annihilate $v_j$. Assign degrees $j$ to $u_j$ and $j+1$ to $v_j$. Each operator increases degree by at least one on nonzero terms, so this action extends to the completion. Applying \eqref{eq:basis} to $u_0$ gives the nine basis vectors in order. Finally $J^6=0$ and $B/J=k$, which proves the assertion about the radical.
\end{proof}

Hua and Zhou \cite[Example~3.11]{HZ} use the nine-dimensional algebra given by $ab+ba=0$ and $a^2(1+b)=b^3$. In $B$ put $b=y$ and $a=x(1+y^2/2)$. Then $ab+ba=0$ and $a^2=y^3-y^4+y^5$, so $a^2(1+b)=b^3$. As $x=a(1-b^2/2+b^4/4)$, the map is surjective and hence an isomorphism by dimension.

\begin{prop}\label{prop:algebra}
The complete Jacobian algebra of $(\Qv,W_\lambda)$ is
\begin{equation}\label{eq:triangular}
 \Lambda=\begin{pmatrix}B&B\otimes_k B\\0&B\end{pmatrix},\qquad
 \dim_k\Lambda=99,\qquad Z(\Lambda)=k.
\end{equation}
Here the two copies of $B$ act on the first tensor factor on the left and on the second on the right, respectively.
\end{prop}
\begin{proof}
A path using $c$ has the form $ucv$ with $u,v$ local words. If its length is at least twelve, one of $u,v$ has length at least six. By closure every series supported in lengths at least twelve vanishes. Thus the two copies of \eqref{eq:basis} and the $81$ words $ucv$ with $u,v$ from the respective bases span. Sending the vertex paths to the diagonal idempotents, the loops to the corresponding generators and $c$ to $1\otimes1$ in the upper right corner gives a homomorphism to the displayed algebra. It is continuous since all paths of length twelve act by zero, and it kills the relations. The spanning words map to a basis. A central element commutes with the diagonal idempotents, hence is diagonal, say with entries $z_L,z_R$. Commutation with $c$ gives $z_L\otimes 1=1\otimes z_R$. Projecting either factor onto $B/J$ shows that the entries are equal scalars. In particular there is no nontrivial central idempotent, so $\Lambda$ is connected.
\end{proof}

\begin{lem}\label{lem:aut}
Every $k$-algebra automorphism of $B$ induces $x\mapsto ax$, $y\mapsto y$ on $J/J^2$, where $a^2=1$.
\end{lem}
\begin{proof}
We use a coefficient comparison as in \cite[proof of Theorem~4.7]{BW}. Give $y$ weight two and $x$ weight three. Write $F_m$ for the span of the basis words of weight at least $m$. Both reductions $yx=-xy$ and $x^2=y^3-y^4$ preserve or raise weight. Thus $F_m F_n\subseteq F_{m+n}$ and $F_{11}=0$. Write the images $X,Y$ of $x,y$ as
\[
 X\equiv\gamma y+ax+A y^2+e xy,\qquad
 Y\equiv by+dx+p y^2+f xy\pmod{F_6}.
\]
The weight-six part of $X^3=0$ is $\gamma^3 y^3$, so $\gamma=0$. Since $x,y$ give a basis of $J/J^2$ by the length reductions, $ab\ne0$. In $X^3$ the term $a^3x^3$ vanishes. The only remaining products that can contribute in weights at most ten contain two copies of $ax$ and one of $Ay^2$. As $y^2$ commutes with $x$, their sum is $3a^2A x^2y^2=3a^2A y^5$. Hence $A=0$.

Using $xy+yx=0$ and $(xy)y+y(xy)=0$, we obtain
\[
 0=XY+YX\equiv 2ad\,y^3+2ap\,xy^2\pmod{F_8}.
\]
The two displayed words have weights six and seven, so $d=p=0$. Now $X-ax\equiv e xy\pmod{F_6}$ and $Y-by\in F_5$. Since $x(xy)+(xy)x=0$, we have
\[
 0=X^2-Y^3+Y^4\equiv(a^2-b^3)y^3+(b^4-a^2)y^4\pmod{F_9}.
\]
Indeed a term in $Y^3$ using $Y-by$ has weight at least $5+2+2=9$. Thus $a^2=b^3=b^4$, giving $b=1$ and $a^2=1$.
\end{proof}

\section{The cluster categories and their morphism spaces}\label{sec:cat}

We use cohomological grading. In a right dg module $M$ the suspension has $(\Sigma M)^j=M^{j+1}$, differential $-d_M$ and unchanged right action. A homogeneous right module map satisfies $f(ma)=f(m)a$. Products of morphisms are written $ab=a\circ b$.

Let $\Gamma_\lambda$ be the complete Ginzburg dg algebra of $(\Qv,W_\lambda)$. To the original arrows, of degree zero, adjoin a reverse arrow $a^*$ of degree $-1$ for every arrow $a$, and a loop $t_i$ of degree $-2$ at each vertex. Put $s=c^*$ and denote the vertex paths by $e_i$. Complete in each degree for path length, counting each arrow of the enlarged quiver once. For $[a,b]=ab-ba$ when one factor has degree zero, set
\[
 D_i=[x_i,x_i^*]+[y_i,y_i^*].
\]
The continuous differential vanishes on the vertex paths and original arrows and satisfies
\begin{equation}\label{eq:diff}
\begin{aligned}
 d x_i^*&=\lambda_i(x_i y_i+y_i x_i),&
 d y_i^*&=\lambda_i(x_i^2-y_i^3+y_i^4),& ds&=0,\\
 d t_L&=D_L+cs,&d t_R&=D_R-sc.
\end{aligned}
\end{equation}
It extends by $d(ab)=(da)b+(-1)^{|a|}a\,db$ for homogeneous $a$ of degree $|a|$. At either vertex $dD_i=0$ since $[x,xy+yx]=x^2y-yx^2$ and $[y,x^2-y^3+y^4]=yx^2-x^2y$. This verifies $d^2=0$ on the remaining generators $t_i$.

For $\Gamma=\Gamma_\lambda$ let $\mathcal D(\Gamma)$ be the derived category of right dg modules. Let $\per\Gamma$ be the smallest full triangulated subcategory containing $\Gamma$ and closed under direct summands, and let $\Dfd(\Gamma)$ consist of objects $M$ with $\sum_j\dim_k H^j(M)<\infty$. All enlarged arrows have nonpositive degree and their differentials belong to the arrow ideal. Thus $\Dfd(\Gamma)\subseteq\per\Gamma$ by \cite[Theorem~2.19(a)]{KY}, since the compact objects of $\mathcal D(\Gamma)$ are the perfect ones. Write $q$ for the projection to the Verdier quotient and put
\[
 \C_\lambda=\per\Gamma/\Dfd(\Gamma),\qquad
 T_\lambda=q\Gamma,\qquad P_i=q(e_i\Gamma).
\]
Here $P_i$ refers to the fixed parameter $\lambda$. The following proposition identifies the morphisms used below.

\begin{prop}\label{prop:category}
The category $\C_\lambda$ is Hom-finite, algebraic and $2$-Calabi--Yau with split idempotents. The object $T_\lambda=P_L\oplus P_R$ is cluster-tilting. The projection induces isomorphisms
\begin{equation}\label{eq:compare}
 \Lambda=H^0\Gamma\xrightarrow{\sim}\End_{\C_\lambda}(T_\lambda),\qquad
 H^{-1}\Gamma\xrightarrow{\sim}\C_\lambda(\Sigma T_\lambda,T_\lambda).
\end{equation}
The first map is an algebra map and the second is a bimodule map for $amb=a\circ m\circ\Sigma b$.
\end{prop}
\begin{proof}
We detail the application of Amiot's construction \cite{A} to the completed algebra. By \cite[Lemma~2.8]{KY}, $H^0\Gamma$ is the complete Jacobian algebra. It is finite-dimensional by Proposition~\ref{prop:algebra}. The graded quiver is finite, the vertex algebra $ke_L\oplus ke_R$ is separable, and the differential of each arrow has length at least two whenever nonzero. The complete Ginzburg algebra is topologically homologically smooth and bimodule $3$-Calabi--Yau by \cite[Theorem~7.17]{KY}. The quiver convention of \cite[\S2.1]{KY} allows loops. To read our products in their composition order one uses the opposite quiver. One can also apply \cite[Theorem~11.2.1(2)]{VdB} directly. Take the identity on the completed tensor algebra as the weak equivalence and the trace taking each vertex idempotent to $1$. The augmentation ideal is the arrow ideal, and $t_L+t_R$ is the degree $-2$ generator over the vertex algebra. The other generators have degrees $0,-1$ and the differential has zero linear part. The identity $d(t_L+t_R)=\sum_a[a,a^*]$ gives the skew pairing $\sum_a(a\otimes a^*-a^*\otimes a)$ over the vertex algebra. Each arrow and its dual give a nonsingular block, including the pair $c,s$.

We explain the relative duality on the ordinary perfect category. Use the pseudo-compact derived category of \cite[\S7.11]{KY}, obtained by inverting quasi-isomorphisms of pseudo-compact dg modules. These are complete modules presented as degreewise inverse limits of finite-dimensional dg quotients, with continuous maps. Forgetting the topology is exact and fully faithful on the triangulated subcategory $\mathcal S$ generated by $e_L\Gamma,e_R\Gamma$. Indeed, on either side a map from $e_i\Gamma$ to a shifted module is determined by the image of $e_i$, and multiplication by that image is continuous on the pseudo-compact side. Maps to acyclic modules are null-homotopic by the same argument. Thus the morphism groups into $\Sigma^j M$ on both sides are $H^j(Me_i)$. For fixed target the comparison extends to the generated subcategory by shifts and the long exact sequences for cones.

Every ordinary object of finite total cohomology is in this image. To see this, consider the simple at $i$ and the kernel of the projection from $e_i\Gamma$ to it. As a graded right module this kernel is the finite direct sum
\[
 \bigoplus_{\rho:i\to j}\rho\, e_j\Gamma
\]
over all enlarged arrows starting at $i$, by grouping paths according to their first arrow \cite[\S2.14]{KY}. The decomposition and its inverse are continuous. Filter the kernel by first taking original arrows, then adjoining the degree $-1$ arrows and finally $t_i$. By \eqref{eq:diff} the differential of a first arrow uses only earlier groups, so the successive quotients are sums of shifts of $e_j\Gamma$. More precisely, the summand for $\rho$ contributes $\Sigma^{-|\rho|}e_j\Gamma$, with differential $(-1)^{|\rho|}d$. The cone of the kernel inclusion therefore represents the simple on both sides. The simples at the two vertices exhaust the simples of $\Lambda$ since the arrow ideal is nilpotent with quotient $k\oplus k$. Finite-dimensional $\Lambda$-modules are successive extensions of them. Write $\tau_{\le j}$ and $\tau_{>j}$ for the standard cohomological truncations. The truncation triangles for the nonpositive dg algebra $\Gamma$ express each object with finite-dimensional total cohomology by finitely many such modules and their shifts. Full faithfulness lifts the extension maps and hence the cones.

For a lift of such an object $N$ to $\mathcal S$, the total graded Hom from any perfect pseudo-compact module is finite-dimensional. This follows for the free module by definition and passes to shifts, cones and summands. Thus the duality of \cite[Lemma~7.16]{KY} applies. With $\Omega$ the derived dual of the diagonal over the completed enveloping algebra, \cite[Theorem~7.17]{KY} gives $\Omega\simeq\Sigma^{-3}\Gamma$ as bimodules. For $M\in\mathcal S$ the duality identifies $D\Hom(N,M)$ with $\Hom(M\widehat\otimes^{\mathbf L}_\Gamma\Omega,N)$, hence with $\Hom(M,\Sigma^3N)$. Transporting along the fully faithful functor just described gives the ordinary formula for $M$ generated by the vertex modules. It extends to their thick closure by taking the images of idempotents on both sides of this natural isomorphism. Thus, bifunctorially,
\begin{equation}\label{eq:relative}
 D\Hom_{\per\Gamma}(N,M)\simeq\Hom_{\per\Gamma}(M,\Sigma^3N)
 \quad(N\in\Dfd(\Gamma),\ M\in\per\Gamma).
\end{equation}

We check the hypotheses of the cluster category theorem of Iyama and Yang \cite[\S5.1]{IY}. Each $H^{-m}\Gamma$ is finite-dimensional. For induction on $m>0$, take the standard truncation triangle
\[
 U=\tau_{\le -m}\Gamma\longrightarrow\Gamma\longrightarrow
 N=\tau_{>-m}\Gamma\longrightarrow\Sigma U.
\]
Here $N$ has finite total cohomology by induction and hence is perfect. For the right module $I=D({}_\Lambda\Lambda)$ in degree zero, truncation at degree $-m$ gives
\[
 D H^{-m}\Gamma\simeq\Hom_\Lambda(H^{-m}\Gamma,I)
 \simeq\Hom_{\mathcal D(\Gamma)}(U,\Sigma^m I)
 \lhook\joinrel\longrightarrow\Hom_{\mathcal D(\Gamma)}(N,\Sigma^{m+1}I).
\]
The first isomorphism evaluates a map to $I$ at $1\in\Lambda$, with inverse sending a functional $\alpha$ to $x\mapsto(a\mapsto\alpha(xa))$. For the second, maps from $\tau_{\le -m-1}U$ and its suspension to $\Sigma^m I$ vanish by $t$-structure orthogonality. The injection follows from $H^m I=0$. The last space is finite-dimensional since this holds with $N$ replaced by any shift of $\Gamma$ and passes to cones and summands. This proves the induction. Consequently $\per\Gamma$ is Hom-finite by taking the same closure in both arguments, and is Krull--Schmidt since the derived category has countable coproducts and hence idempotents split there and in its thick subcategories.

The object $\Gamma$ generates $\per\Gamma$ and has no positive self-extensions. Thus $\add\Gamma$ is silting. It is a dualizing $k$-variety since it is the category of finitely generated projectives over the finite-dimensional algebra $\Lambda$ \cite[\S5.1]{IY}. Every perfect module has cohomology bounded above and finite in each degree. Thus each upper truncation $\tau_{>j}M$ is in $\Dfd(\Gamma)$, and the other truncation is perfect as well. The standard $t$-structure therefore restricts to $\per\Gamma$. It is right adjacent to $\add\Gamma$ since $\Hom(\Gamma,\Sigma^j M)=H^j M$, and its nonnegative part lies in $\Dfd(\Gamma)$.

Together with \eqref{eq:relative} these are the three conditions for a $3$-Calabi--Yau triple. By \cite[Theorem~5.8 and Proposition~5.9]{IY}, the quotient is $2$-Calabi--Yau, is additively equivalent to a full subcategory of $\per\Gamma$, and has cluster-tilting subcategory $q(\add\Gamma)\simeq\add\Gamma$. In particular it is Hom-finite. This cluster-tilting subcategory has split idempotents, so the quotient does too by \cite[Theorem~2.9]{IY}. The dg quotient described in \cite[\S4, before Theorem~4.17]{HK} provides a pretriangulated enhancement. In an exact dg model the category of closed degree-zero maps is Frobenius and its stable category is the homotopy category \cite[\S9.5]{K}. Thus $\C_\lambda$ is algebraic.

Finally \cite[Proposition~5.9]{IY} identifies the maps induced by $q$ on $\Hom(\Gamma,\Sigma^j\Gamma)$ for $j\le 1$ as isomorphisms. See also \cite[Theorem~4.17]{HK} for $j\le0$. Taking $j=0,-1$ and shifting the source gives \eqref{eq:compare}. Left multiplication on the regular right module identifies the two compositions with the indicated actions, and $q$ preserves them.
\end{proof}

In particular $e_i\Lambda e_j=\C_\lambda(P_j,P_i)$. The local endomorphism rings and the unequal dimensions of the two off-diagonal spaces show that $P_L,P_R$ are nonisomorphic indecomposables. In these conventions
\[
 c:P_R\longrightarrow P_L,\qquad s:\Sigma P_L\longrightarrow P_R,
 \qquad cs=c\circ s,\qquad sc=s\circ\Sigma c.
\]

\section{Toda brackets at the two vertices}\label{sec:marked}

We call equivalences carrying $T_\lambda$ to $T_\mu$ up to isomorphism \emph{marked}. We use the following convention for a triple Toda bracket, cf.\ \cite[\S3]{CF}.

\subsection{The cone calculation}
For maps $A\xrightarrow{v}B_1\xrightarrow{H}B_2\xrightarrow{u}E$ in a triangulated category $\C$ with $Hv=uH=0$, complete $H$ to a triangle
\[
 B_1\xrightarrow{H} B_2\xrightarrow{j} Z\xrightarrow{p}\Sigma B_1.
\]
The bracket $\langle u,H,v\rangle\subseteq\C(\Sigma A,E)$ consists of the maps $-r\ell$ for which $p\ell=\Sigma v$ and $rj=u$. Exactness gives both lifts, and an isomorphism of triangles fixing $H$ identifies the choices for different triangles. The changes of lifts are $\ell\mapsto\ell+jf$ and $r\mapsto r+gp$. Since $pj=0$, the bracket is a coset modulo
\begin{equation}\label{eq:indet}
 u\C(\Sigma A,B_2)+\C(\Sigma B_1,E)\,\Sigma v.
\end{equation}
For an exact functor $F$ with suspension isomorphism $\omega:F\Sigma\to\Sigma F$, the last map of the image triangle is $\omega_{B_1}F(p)$. The new lifts are $F(\ell)\omega_A^{-1}$ and $F(r)$, since $\omega_{B_1}F(p\ell)\omega_A^{-1}=\Sigma F(v)$ by naturality. Thus $F(-r\ell)\omega_A^{-1}$ belongs to the bracket of the images.

For closed maps of degree zero between dg modules, let $J_1,J_2$ have degree $-1$ with $dJ_1=Hv$ and $dJ_2=uH$ in the mapping complexes. Here $df=d_{\rm target}f-(-1)^{|f|}f d_{\rm source}$. In the cone $B_2\oplus\Sigma B_1$, let $j$ include the first summand and $p$ project onto the second. Take
\[
 d_Z=\begin{pmatrix}d_{B_2}&H\\0&-d_{B_1}\end{pmatrix},\qquad
 \ell=\binom{-J_1}{\Sigma v},\qquad r=(u, J_2).
\]
The upper component of the chain map equation for $\ell$ is $d_{B_2}J_1+J_1d_A=Hv$, and the second component for $r$ is $d_E J_2+J_2 d_{B_1}=uH$. Thus $-r\ell=uJ_1-J_2v$ represents a bracket member in the perfect category whenever these modules are perfect, and its projection represents one in the quotient.

\subsection{Two bracket values}
At vertex $i$ write $x=x_i$, $y=y_i$ and use the following maps from $P_i$ to $P_i^2$, then to $P_i^2$, then back to $P_i$:
\begin{equation}\label{eq:matrix}
 v=\binom{x}{y},\qquad
 H=\begin{pmatrix}y&x\\ x&-y^2+y^3\end{pmatrix},\qquad u=(x,y).
\end{equation}
The entries of $Hv$ and $uH$, in column and row order respectively, are $xy+yx$ and $x^2-y^3+y^4$. For the lifts to $e_i\Gamma_\lambda$ we can therefore take $J_1$ and $J_2$ to be the column and row with entries $x_i^*/\lambda_i,y_i^*/\lambda_i$. The resulting member is the class of $D_i/\lambda_i$. Write $p_L=cs$, $p_R=sc$, $\epsilon_L=-1$ and $\epsilon_R=1$. By \eqref{eq:diff}, this class is
\begin{equation}\label{eq:value}
 \xi_i=\epsilon_i p_i/\lambda_i\quad\text{in }\C_\lambda(\Sigma P_i,P_i).
\end{equation}

\begin{lem}\label{lem:length}
At each vertex, taking the part of length two of a degree $-1$ cycle modulo $k\,dt_i$ defines a linear map on $\C_\lambda(\Sigma P_i,P_i)$. It is nonzero on $p_i$ and kills \eqref{eq:indet} for \eqref{eq:matrix}, also after replacing $x,y$ by any two elements of the radical of $B$ for which the bracket is defined.
\end{lem}
\begin{proof}
Use \eqref{eq:compare} to represent morphisms by cycles in $e_i\Gamma_\lambda e_i$. The target of the map is the span of paths of degree $-1$ and length two in this corner, modulo $k\,dt_i$. The differential raises length by at least one. The only term of degree $-2$ and length one in the corner is a multiple of $t_i$. Thus changes of representative contribute only multiples of $dt_i$ at length two. The path $p_i$ survives since $dt_i$ also contains the four distinct loop words of $D_i$.

The length-one part of a degree $-1$ cycle in this corner is a combination of $x_i^*,y_i^*$. The length-two parts of their differentials are $\lambda_i(xy+yx)$ and $\lambda_i x^2$, linearly independent in the free path space. Hence every such cycle starts in length at least two. Both morphism spaces in \eqref{eq:indet} are direct sums of this corner by \eqref{eq:compare}, so the same length bound holds entrywise. Multiplication on either side by a radical entry adds at least one to the length, proving the claim.
\end{proof}

\begin{prop}\label{prop:marked}
A marked additive triangle equivalence $F:\C_\lambda\to\C_\mu$ induces an automorphism $\sigma$ of $k$ on the center of $\End(T_\lambda)$, and $\sigma(\lambda)=\mu$.
\end{prop}
\begin{proof}
By Krull--Schmidt the summands match up to permutation. Since $\C_\lambda(P_L,P_R)=0$ while $\C_\lambda(P_R,P_L)\ne0$, and the same holds in the target, they match vertex by vertex. Choose corresponding identifications and let $b:F T_\lambda\to T_\mu$ be their direct sum. Write $\omega:F\Sigma\to\Sigma F$ for the suspension isomorphism. The maps on degrees zero and $-1$ are
\[
 \phi(a)=bF(a)b^{-1},\qquad
 \psi(m)=bF(m)\omega_{T_\lambda}^{-1}\Sigma(b^{-1}).
\]
Naturality of $\omega$ gives $\psi(amb')=\phi(a)\psi(m)\phi(b')$ for any degree-zero $a,b'$. By \eqref{eq:triangular}, $\phi$ sends scalar identities to scalar identities by a field automorphism $\sigma$. Hence both maps are $\sigma$-semilinear.

Use $p_i,t_i$ in the target for the following length computations. In $\Gamma_\mu$ choose representatives for $\phi(c)$ and $\psi(s)$ in their respective corners. They have no constant terms, and their linear terms must be $gc$ and $hs$ for some $g,h\in k$. Thus the length-two part of $\psi(\xi_i)$ modulo $k\,dt_i$ is
\begin{equation}\label{eq:source}
 \frac{\epsilon_i gh}{\sigma(\lambda_i)}\,p_i.
\end{equation}
Indeed the two products are $\phi(c)\psi(s)$ and $\psi(s)\phi(c)$, so the same $g,h$ occur at both vertices.

Using the direct sum of the chosen identifications on each $F(P_i^2)$, the image matrices are obtained by applying $\phi$ entrywise. Composing the corner map of $\phi$ with coefficientwise $\sigma^{-1}$ on its source gives a $k$-algebra automorphism of $B$, since both defining relations have rational coefficients. By Lemma~\ref{lem:aut} we may choose lifts $X,Y$ of $\phi(x),\phi(y)$ with linear parts $ax,y$ and $a^2=1$. Use these same lifts throughout \eqref{eq:matrix}. Its two products have entries
\[
 XY+YX=dN_1,\qquad X^2-Y^3+Y^4=dN_2
\]
for some degree $-1$ corner elements $N_1,N_2$, since the products vanish in $H^0\Gamma_\mu$. Comparing quadratic parts in the free path algebra forces the length-one parts of $N_1,N_2$ to be
\[
 \frac{a}{\mu_i}x_i^*,\qquad \frac{a^2}{\mu_i}y_i^*,
 \qquad \mu_L=1,\quad \mu_R=\mu.
\]
Taking the same pair for the column and row homotopies gives the bracket member represented by $[X,N_1]+[Y,N_2]$. Its quadratic part is $a^2D_i/\mu_i$, which equals $\epsilon_i p_i/\mu_i$ modulo $k\,dt_i$.

By exactness $\psi(\xi_i)$ belongs to this bracket. Lemma~\ref{lem:length} in the target identifies its length-two value with the one just computed. Comparing with \eqref{eq:source} on the surviving path $p_i$ gives $gh/\sigma(\lambda_i)=1/\mu_i$. At $L$ this gives $gh=1$, and at $R$ it gives $\sigma(\lambda)=\mu$.
\end{proof}

\section{Rigid objects with two indecomposable summands}\label{sec:rigid}

Fix $\C=\C_\mu$. For this section write $P=P_R$, $Q=P_L$, so that $T_\mu=P\oplus Q$ and
\begin{equation}\label{eq:blocks}
 \End(P)=\End(Q)=B,\qquad \C(Q,P)=0,\qquad
 \C(P,Q)=B\otimes_k B.
\end{equation}
In the last bimodule the left action is by $\End(Q)$ and the right action by $\End(P)$. It is free of rank nine on each side. Call an object $X$ rigid if $\C(X,\Sigma X)=0$.

\begin{prop}\label{prop:rigid}
Let $X$ be a basic rigid object in $\C$ with exactly two indecomposable summands. For some $n\in\mathbb Z$ we have
\[
 \Sigma^n X\simeq P\oplus Q\qquad\text{or}\qquad
 \Sigma^n X\simeq P\oplus\Sigma Q.
\]
\end{prop}
\begin{proof}
We first recall the presentation argument of Dehy and Keller \cite[\S\S2.1--2.2]{DK}. For each integer $n$ let $X_n=\Sigma^n X$. Take a right $\add T_\mu$-approximation $p:C\to X_n$, meaning that every map from an object of $\add T_\mu$ to $X_n$ factors through $p$. Taking the components of $p$ to be a basis of $\C(T_\mu,X_n)$ suffices. Complete $p$ to a triangle
\begin{equation}\label{eq:present}
 A\xrightarrow{f} C\xrightarrow{p}X_n\longrightarrow\Sigma A.
\end{equation}
Applying $\C(T_\mu,-)$ gives $\C(T_\mu,\Sigma A)=0$ by surjectivity and rigidity of $T_\mu$. Hence $A\in\add T_\mu$. An invertible matrix entry of $f$ can be split off by clearing its row and column. Its cone is zero. Repeating this operation gives \eqref{eq:present} with all components of $f$ noninvertible. The remaining map $p$ is still a right approximation by exactness and $\C(T_\mu,\Sigma A)=0$.

For any $g:A\to C$, exactness of $\C(-,X_n)$ gives $pg=\ell f$ for some $\ell:C\to X_n$, since $\C(\Sigma^{-1}X_n,X_n)=0$. Write $\ell=ph$. Then $p(g-hf)=0$, whence $g-hf$ factors through $f$. Thus the linear map
\begin{equation}\label{eq:tangent}
 \End(C)\oplus\End(A)\longrightarrow\C(A,C),\qquad (h,k')\longmapsto hf-fk'
\end{equation}
is surjective. In particular $A,C$ have no common indecomposable summand. Otherwise the corresponding entry on the right would always belong to $J$, since products through the other vertex are zero by \eqref{eq:blocks} and the same-vertex entries of $f$ belong to $J$. The identity in that entry could not be obtained.

If $A=0$ or $C=0$, then $X_n\simeq T_\mu$ or $X_{n-1}\simeq T_\mu$, respectively, since $X_n$ is basic with two summands. If $A=Q^a$ and $C=P^b$ with $a,b>0$, then $f=0$ and $X_n\simeq P^b\oplus\Sigma Q^a$. Since $\C(P,\Sigma Q)=0$, the two indecomposables are distinct, so $a=b=1$.

Suppose that no shift as in the proposition exists. The only remaining possibility for every $n\in\mathbb Z$ is a triangle
\begin{equation}\label{eq:allshifts}
 P^{a_n}\xrightarrow{f_n}Q^{b_n}\longrightarrow X_n\longrightarrow\Sigma P^{a_n},
 \qquad a_n,b_n>0.
\end{equation}
Fix $n$ and omit the subscript on $a,b,f$. The pair of identities belongs to the kernel of \eqref{eq:tangent}. Counting dimensions gives $81ab\le 9a^2+9b^2-1$, so
\begin{equation}\label{eq:positive}
 a_n^2+b_n^2-9a_nb_n>0.
\end{equation}

We claim that both maps
\begin{equation}\label{eq:ranks}
 \C(P,f): B^a\longrightarrow B^{9b},\qquad
 \C(f,Q): B^b\longrightarrow B^{9a}
\end{equation}
have maximal $k$-rank. The first is a map of right $B$-modules and the second of left $B$-modules. As $g$ varies in $\C(P^a,Q^b)$, the maps $\C(P,g)$ exhaust all matrices of the first type. Indeed each of the $ab$ entries in $B\otimes_k B$ specifies nine arbitrary right-module coordinates by expanding the first factor in \eqref{eq:basis}. Independently, expanding the second factor gives all matrices of the second type for $\C(g,Q)$.

For either map in \eqref{eq:ranks} let $M$ be its reduction modulo $J$. For $g=hf-fk'$ we have
\[
\begin{aligned}
 \C(P,g)&=\C(P,h)\C(P,f)-\C(P,f)\C(P,k'),\\
 \C(g,Q)&=\C(f,Q)\C(h,Q)-\C(k',Q)\C(f,Q).
\end{aligned}
\]
Thus by \eqref{eq:tangent} every reduced matrix of the given size is of the form $UM+MV$ for suitable matrices $U,V$ over $k$. Each such matrix takes $\ker M$ into $\operatorname{im}M$. If both the kernel and cokernel were nonzero, some linear map would take a nonzero kernel vector outside the image. This contradicts the surjectivity just proved. Thus $M$ has full rank. A square submatrix of maximal size invertible modulo $J$ lifts to an invertible submatrix over $B$, since errors in a lifted inverse belong to the nilpotent matrix ideal over $J$ and can be removed by a finite geometric series. The same holds over the opposite ring. Hence the two maps split as injections or surjections according to size, proving the claim.

For $S=P,Q$, the space $\C(S,X_n)$ is the cokernel of $\C(S,f_n)$ by rigidity of $T_\mu$. The next part of the long exact sequence gives
\[
 0\longrightarrow\C(S,X_{n+1})\longrightarrow\C(S,\Sigma^2 P^{a_n})
 \xrightarrow{\C(S,\Sigma^2 f_n)}\C(S,\Sigma^2 Q^{b_n}).
\]
By the bifunctorial $2$-Calabi--Yau duality the last arrow is dual to $\C(f_n,S)$. It follows that $\C(S,X_{n+1})\simeq D\operatorname{coker}\C(f_n,S)$. Using \eqref{eq:blocks} and \eqref{eq:ranks} gives
\begin{equation}\label{eq:dimensions}
\begin{array}{c|cc}
 & \dim_k\C(S,X_n)/9 & \dim_k\C(S,X_{n+1})/9\\ \hline
 S=P & \max(9b_n-a_n,0) & a_n\\
 S=Q & b_n & \max(9a_n-b_n,0).
\end{array}
\end{equation}
For example, the first entry is $9b_n-\min(a_n,9b_n)$, and the entry to its right comes from the zero space $\C(Q^{b_n},P)$.

Comparing the first row at $n-1,n$ and the second at $n,n+1$, we obtain
\[
 a_{n-1}=9b_n-a_n,\qquad b_{n+1}=9a_n-b_n,
\]
since $a_{n-1}$ and $b_{n+1}$ are positive. Substitution in \eqref{eq:positive} yields
\[
 0<a_n^2+b_n^2-9a_nb_n=a_n^2-b_nb_{n+1}=b_n^2-a_{n-1}a_n.
\]
Choose a least member of $\{a_n,b_n:n\in\mathbb Z\}$. If it is $a_n$, then $a_n^2\le b_nb_{n+1}$. If it is $b_n$, then $b_n^2\le a_{n-1}a_n$. Both cases give a contradiction.
\end{proof}

\section{Changing the cluster-tilting object}\label{sec:change}

In $\C_\mu$ write $P_i$ for the image of $e_i\Gamma_\mu$ in the quotient.

\begin{prop}\label{prop:change}
There is a $k$-linear triangle equivalence
\[
 \C_\mu\longrightarrow\C_{-1/\mu}
 \quad\text{taking}\quad P_R\oplus\Sigma P_L\longmapsto T_{-1/\mu}.
\]
\end{prop}
\begin{proof}
Work over $\Gamma_\mu$ and let
\[
 G_L=e_R\Gamma_\mu,\qquad G_R=\Sigma(e_L\Gamma_\mu),\qquad
 G=G_L\oplus G_R.
\]
Let $E=\End_{\rm dg}(G)$ be the dg algebra of graded right-module endomorphisms with the mapping complex differential. Write $\bar L=R$, $\bar R=L$ and $d_L=0,d_R=1$ for the two shifts. A path $w$ from $\bar i$ to $\bar j$ gives a map $G_j\to G_i$ by left multiplication. Its degree and differential in $E$ are
\begin{equation}\label{eq:regrade}
 |w|_E=|w|+d_j-d_i,\qquad d_E(w)=(-1)^{d_i}d_{\Gamma_\mu}(w).
\end{equation}
Indeed the generator of $G_j$ has degree $-d_j$ and its image has degree $|w|-d_i$. On a homogeneous element $z$ the two terms involving $w\,dz$ in the mapping differential cancel because $d_i+|w|$ and $|w|_E+d_j$ have the same parity. Composition is ordinary multiplication of paths. Every homogeneous map is determined by its values on the two generators, so these descriptions include series of paths.

Put $\nu=-1/\mu$. Mark generators of $\Gamma_\nu$ by primes. The following assignment defines a dg isomorphism $\alpha:\Gamma_\nu\to E$, where $z$ denotes either loop $x$ or $y$ and $e_i'$ goes to the projection onto $G_i$:
\begin{equation}\label{eq:swap}
\begin{array}{c|cccccccc}
 &z'_L&z'_R&c'&s'&(z'_L)^*&(z'_R)^*&t'_L&t'_R\\ \hline
 \text{image}&z_R&z_L&s&\nu c&\mu^{-1}z_R^*&-\nu z_L^*&\mu^{-1}t_R&\nu t_L.
\end{array}
\end{equation}
By \eqref{eq:regrade}, $s$ now has degree zero and $c$ has degree $-1$. Each arrow has been renamed and multiplied by a nonzero scalar. The inverse substitution preserves lengths as well, so both substitutions extend to the completions. The images of the original arrows and of $s'$ are closed. For either loop derivative, the factor $\mu^{-1}$ cancels $\mu$ at the old vertex $R$, while the differential at the shifted old vertex $L$ changes $-\nu$ to $\nu$. Finally the differentials of the last two images are
\[
 \mu^{-1}(D_R-sc)=\mu^{-1}D_R+\nu sc,\qquad
 -\nu(D_L+cs)=-\nu D_L-\nu cs.
\]
These are exactly the images of $D'_L+c's'$ and $D'_R-s'c'$. This verifies \eqref{eq:swap}.

For each $N$, precomposition makes $\Hom_{\rm dg}(G,N)$ a right dg $E$-module. The functor $\Hom_{\rm dg}(G,-)$ acts on morphisms by postcomposition. It commutes with suspensions and mapping cones and preserves quasi-isomorphisms, since $G$ is a sum of shifts of summands of the free module. Denote its derived functor by $H$. We have $H(G)=E$, and for every dg module $N$ and integer $j$, the map
\[
 \Hom_{\mathcal D(\Gamma_\mu)}(G,\Sigma^j N)
 \longrightarrow \Hom_{\mathcal D(E)}(E,\Sigma^j H(N))
\]
is an isomorphism. Both sides compute $H^j\Hom_{\rm dg}(G,N)$, and evaluation at $1_G$ identifies the map with the identity. For fixed $N$ the objects $X$ for which $\Hom(X,\Sigma^j N)\to\Hom(HX,\Sigma^j HN)$ is bijective for all $j$ form a thick subcategory by exactness and passage to summands. Since $G$ generates $\per\Gamma_\mu$, the functor is fully faithful there. Its image lies in $\per E$, contains $E$ and is closed under cones and summands by full faithfulness and idempotent completeness. Thus it is all of $\per E$.

For each $j$, evaluation on the two generators gives
\[
 H^j(H(N))\simeq H^j(Ne_R)\oplus H^{j-1}(Ne_L).
\]
In the shifted summand a map of degree $j$ takes the generator of degree $-1$ to degree $j-1$, and the differential on its value is $d_N$. Consequently finite total cohomology is preserved and reflected. Restriction of scalars along $\alpha$ identifies $H(G_i)$ with $e'_i\Gamma_\nu$. The induced equivalence of Verdier quotients therefore sends $P_R\oplus\Sigma P_L$ to $T_\nu$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:class}]
Propositions~\ref{prop:algebra} and~\ref{prop:category} give the common algebra. Let $F:\C_\lambda\to\C_\mu$ be an additive triangle equivalence. It preserves direct sums, indecomposability, distinct isomorphism classes and rigidity. By Proposition~\ref{prop:rigid}, after postcomposing $F$ with a power of the suspension in $\C_\mu$, its value on $T_\lambda$ is isomorphic to $T_\mu$ or to $P_R\oplus\Sigma P_L$. In the latter case compose further with the equivalence in Proposition~\ref{prop:change}. We obtain a marked equivalence to $\C_\mu$ or $\C_{-1/\mu}$. Proposition~\ref{prop:marked} gives the required condition. If $F$ is $k$-linear, so is the resulting equivalence, and $\sigma$ is the identity.

Conversely, applying $\sigma\in\Aut(k)$ to the coefficients of every path gives a $\sigma$-semilinear dg ring isomorphism $\Gamma_\lambda\to\Gamma_{\sigma(\lambda)}$ by \eqref{eq:diff}. It preserves path length. Transport right modules along its inverse, with a scalar $a$ acting on the transported module by the old scalar $\sigma^{-1}(a)$. This is an additive equivalence commuting with cones and suspension. It preserves quasi-isomorphisms, takes the regular module to a regular module and preserves cohomology dimensions. Hence it induces a triangle equivalence $\C_\lambda\to\C_{\sigma(\lambda)}$. If $\sigma(\lambda)=-1/\mu$, compose with the inverse of the equivalence of Proposition~\ref{prop:change}. For $\sigma=1$ all these operations are $k$-linear.
\end{proof}

\begin{samepage}
\begin{proof}[Proof of Theorem~\ref{thm:negative}]
Take the algebra \eqref{eq:triangular} and let $\lambda$ run over the positive real numbers. For $\mu>0$ we have $-1/\mu<0$, so Theorem~\ref{thm:class}(1) distinguishes any two distinct positive parameters. For $\lambda=1$ and $\mu=2$, every field automorphism fixes $1$, which is neither $2$ nor $-1/2$. Theorem~\ref{thm:class}(2) excludes an additive triangle equivalence as well.
\end{proof}
\end{samepage}

\begingroup
\emergencystretch=2em

\endgroup
\par\medskip
\begingroup\small
\noindent\textsc{Zhili College, Tsinghua University, Beijing 100084, China}\par
\noindent\textit{Email address:}\enspace\mbox{\href{mailto:tangqy24@mails.tsinghua.edu.cn}{\texttt{tangqy24@mails.tsinghua.edu.cn}}}\par
\endgroup
\end{document}